\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=25mm,top=25mm,bottom=25mm,headheight=16pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathpazo,microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{booktabs,array,caption,fancyhdr,titlesec}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{hyperref}
\definecolor{ink}{HTML}{17364A}
\definecolor{accent}{HTML}{006962}
\definecolor{dimink}{HTML}{435968}
\hypersetup{colorlinks=true,citecolor=accent,linkcolor=ink,urlcolor=accent,
 pdftitle={Yoselin on a Hard Bipartite Family for Connected Domination}, pdfauthor={Frank Vega},pdfsubject={Connected dominating set, line graph, edge dominating set, approximation}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\textsc{doi}\,\nolinkurl{#1}}}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.7em}{}
\titlespacing*{\section}{0pt}{2ex plus .5ex minus .2ex}{.8ex}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\lean}[1]{{\urlstyle{tt}\nolinkurl{#1}}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\fontsize{19}{23}\selectfont\bfseries\color{ink}
Yoselin on a Hard Bipartite Family\\for Connected Domination\par}
\vspace{8pt}
{\large Frank Vega\par}
\vspace{4pt}
{\small\itshape Dedicated to Yoselin\par}
\end{center}
\smallskip
\begin{quote}
\small\noindent\textbf{\color{ink}Abstract.}
We construct a bipartite graph \(G(B)\) of diameter four from each
nonempty cubic graph \(B\) on \(q\) vertices. Minimum connected domination
on this family is APX-hard. Its optimum is \(q+2+\tau(B)\), where
\(\tau(B)\) is the minimum vertex cover size of \(B\).
For the same input we determine the entire set returned by Yoselin.
The active vertices of the line graph are connected by edges of weight
strictly below \(1/2\). Consequently the minimum spanning tree never
uses a degree-two incidence vertex as a pivot. The algorithm returns
exactly \(2q+2\) vertices, independently of the root and all tie choices.
The sharp finite bound is \((4q+4)/(3q+4)\) for every admissible
\(q\ge 6\), and the supremum is \(4/3\). We give Lean proofs of the
graph properties, size identities and inequalities for the constructed
family, using the cut property of the tree step.
\end{quote}

\section{Construction of the bipartite graph}\label{sec:construction}
A \emph{connected dominating set} (CDS) of a graph \(G\) is a nonempty
set \(S\) that induces a connected subgraph and has a neighbour of every
vertex outside \(S\). Write \(\gamma_c(G)\) for its minimum size.
We ask how large the CDS returned by Yoselin~\cite{Vega2026Free}
can be on one family where computing \(\gamma_c\) is hard.

\begin{definition}[The map \(B\mapsto G(B)\)]\label{def:construction}
Start with a nonempty finite simple cubic graph \(B=(U,E_B)\), possibly
disconnected, and put \(q=|U|\). Set \(C=U\times\{0,1\}\), write
\(u_i=(u,i)\) and put \(C_u=\{u_0,u_1\}\). Define \(H=B[K_2]\) on
\(C\) by the adjacency rule
\[
 u_i\sim_H v_j \quad\Longleftrightarrow\quad
 u_i\ne v_j\ \text{ and }\ (u=v\ \text{ or }\ uv\in E_B).
\]
Use a distinct vertex \(m_e\) for each unordered edge \(e\in E(H)\)
and put \(M=\{m_e:e\in E(H)\}\). Add two hubs \(h_0,h_1\) and two
leaves \(\ell_0,\ell_1\). Define the vertex and edge sets by
\[
\begin{aligned}
 V(G(B))&=C\mathbin{\dot\cup}M\mathbin{\dot\cup}
          \{h_0,h_1,\ell_0,\ell_1\},\\
 E(G(B))&=\{\{x,m_e\}:e\in E(H),\ x\in e\}\\
 &\quad{}\cup\{\{x,h_i\}:x\in C,\ i\in\{0,1\}\}
       \cup\{\{h_i,\ell_i\}:i\in\{0,1\}\}.
\end{aligned}
\]
Write \(G=G(B)\) and \(m_{xy}=m_{\{x,y\}}\).
\end{definition}

Each edge of \(H\) becomes a path of length two. The new graph is
simple because its three edge classes join distinct types of vertices
and every incidence vertex has its own edge label.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  cand/.style={draw=ink,fill=ink!8,circle,minimum size=6.5mm,inner sep=1pt},
  mid/.style={draw=accent,fill=accent,circle,inner sep=2pt},
  line/.style={draw=dimink,line width=.65pt}]
\node[cand] (a) at (0,1.65) {\(u_0\)};
\node[cand] (b) at (0,0) {\(u_1\)};
\node[cand] (c) at (5,1.65) {\(v_0\)};
\node[cand] (d) at (5,0) {\(v_1\)};
\draw[line] (a) -- node[mid] {} (b);
\draw[line] (c) -- node[mid] {} (d);
\draw[line] (a) -- node[mid] {} (c);
\draw[line] (b) -- node[mid] {} (d);
\draw[line] (a) -- node[mid,pos=.28] {} (d);
\draw[line,preaction={draw=white,line width=3pt}] (b) -- node[mid,pos=.72] {} (c);
\node[align=left,anchor=west,text width=6cm,font=\small] at (6,.84)
{Each dot represents a distinct incidence vertex. Both hubs also see all four candidates.};
\end{tikzpicture}
\caption{Two adjacent blocks of the base graph after subdivision.
The crossing of the diagonals has no vertex.}\label{fig:blocks}
\end{figure}

\begin{proposition}\label{prop:structure}
The graph \(G(B)\) is connected, bipartite and triangle-free, with
diameter four, \(9q+4\) vertices and \(18q+2\) edges. Its degrees are
\[
 \deg(x)=9\ (x\in C),\quad \deg(m)=2\ (m\in M),\quad
 \deg(h_i)=2q+1,\quad \deg(\ell_i)=1.
\]
\end{proposition}
\begin{proof}
Each candidate has one neighbour in its own block of \(H\) and two
in each of three adjacent blocks. Hence \(|E(H)|=2q\cdot7/2=7q\).
In \(G\) these seven neighbours are replaced by seven incidence
vertices, and each candidate gains the two hubs. The edge definition
gives the remaining degrees directly. Counting vertices gives
\(2q+7q+4\), and counting edges gives \(14q+4q+2\).

Every edge joins \(C\cup\{\ell_0,\ell_1\}\) to \(M\cup\{h_0,h_1\}\),
which proves bipartiteness and excludes triangles. Each hub reaches
every nonleaf within two steps. Thus every pair of nonleaves has
distance at most four, and each leaf reaches every nonleaf within
three steps. The hubs are nonadjacent and share a candidate, so their
private leaves are exactly four steps apart.
\end{proof}

\section{The optimum and the reduction}\label{sec:hardness}
Write \(\tau(B)\) and \(\alpha(B)\) for the minimum vertex cover and
maximum independent set sizes of \(B\). They sum to \(q\) by complementation.

\begin{theorem}\label{thm:opt}
For every nonempty finite simple cubic base \(B\),
\[
  \gamma_c(G(B))=q+2+\tau(B)=2q+2-\alpha(B).
\]
Every CDS \(S\) of \(G(B)\) yields a cover \(Y\) of \(B\) with
\(q+2+|Y|\le |S|\). Every cover \(Y\) yields a CDS of size exactly
\(q+2+|Y|\).
\end{theorem}
\begin{proof}
Both hubs belong to \(S\). Omitting a hub would force its private leaf
into \(S\) as an isolated vertex, and that leaf alone cannot dominate
\(G\). Now consider an incidence vertex \(m_{xy}\).
If \(x,y\notin S\), the vertex \(m_{xy}\) is either undominated or
isolated in \(G[S]\), which contains both hubs. Hence \(S\cap C\)
covers every edge of \(H\).

The edge inside \(C_u\) forces at least one selected candidate per block.
Let \(Y=\{u:C_u\subseteq S\}\). If adjacent blocks were both outside
\(Y\), their two omitted candidates would be adjacent in \(H\), a
contradiction. Thus \(Y\) is a cover of \(B\). Counting the second
candidate of each full block gives \(|S|\ge 2+q+|Y|\).

Conversely, given a cover \(Y\), select both hubs, all \(u_0\), and
\(u_1\) for \(u\in Y\). Every internal edge of \(H\) has a selected end.
For each base edge one of the two blocks is selected in full, so every
crossing edge of \(H\) also has a selected end. This dominates \(M\).
The hubs dominate all remaining vertices and are connected through any
selected candidate. Taking minima gives the two identities.
\end{proof}

\begin{corollary}\label{cor:hard}
Exact minimum connected domination is NP-hard on this family. The
optimization problem is APX-hard via an L-reduction with constants
\(4\) and \(1\).
\end{corollary}
\begin{proof}
Minimum vertex cover is APX-complete on cubic graphs
\cite{AlimontiKann2000}. The construction takes linear time in \(q\).
The threshold equivalence
\[
 \tau(B)\le t \quad\Longleftrightarrow\quad
 \gamma_c(G(B))\le q+2+t
\]
proves the exact hardness. Every base cover must meet \(3q/2\) edges
and each vertex meets three. Thus \(\tau(B)\ge q/2\ge2\), giving
\(\gamma_c(G(B))\le4\tau(B)\).
The linear-time decoding in Theorem~\ref{thm:opt} gives
\[
 0\le |Y|-\tau(B)\le |S|-\gamma_c(G(B)).
\]
These are the two requirements of the stated L-reduction.
\end{proof}

\section{Why Yoselin returns exactly the candidates and hubs}\label{sec:mst}
The vertices of \(L(G)\) are the edges of \(G\). Two distinct edges
\(e,e'\) of \(G\) that meet at \(v\) form a \emph{link} of \(L(G)\).
Its pivot is \(v\) and its weight is \(1/\deg_G(v)\). On this family
the weights have a strict separation,
\[
 \underbrace{\frac{1}{2q+1}}_{\text{hub}}\ \le\
 \underbrace{\frac19}_{\text{candidate}}\ <\
 \underbrace{\frac12}_{\text{incidence vertex}} .
\]
A leaf cannot be a pivot.

The default solver in Yoselin uses weighted connected edge domination
of \(L(G)\) following Fujito~\cite{Fujito2001}. Its final step
\lean{_finish} runs Kruskal's algorithm with the original weights
on an induced subgraph \(L(G)[W]\), then deletes dispensable tree
leaves. The positive common rescaling to integer weights preserves
all comparisons. The special branch for stars cannot apply because
the edges at a single candidate give a clique of order nine in \(L(G)\).

Let \(F\) be the retained links. The solver checks that \(F\) is
connected and edge dominating, meaning that every link has an endpoint
in common with some link in \(F\). Let \(P(F)\) denote its pivots.
The shortcut returns
\[
 D=P(F)\cup\{h_0,h_1\},
\]
since the hubs are precisely the neighbours of leaves. Both hubs are
forced in every CDS by Theorem~\ref{thm:opt}, so any CDS retaining the
same first pivots contains \(D\). We analyze successful returns of this
procedure. The proof uses the order of the weights in the tree step and
requires no estimate on the weight of \(F\).

\begin{lemma}\label{lem:cheap}
Let \(X\subseteq W\) consist of the endpoints of links in \(F\). Then
the links of weight strictly below \(1/2\) connect all vertices of
\(L(G)[X]\). No member of \(F\) pivots at a vertex of \(M\).
\end{lemma}
\begin{proof}
Call an edge of \(G\) active if it belongs to \(X\).
Two inactive edges cannot share a vertex, since their link would be
undominated. Consequently each candidate \(x\) has at least one active
edge among \(h_0x,h_1x\). For each hub at most one of its edges to
candidates is inactive. As \(2q>2\), some candidate \(z\) has both
\(h_0z\) and \(h_1z\) active.

At each hub the active edges form a clique of links of weight
\(1/(2q+1)\). The link through \(z\) joins these two cliques with
weight \(1/9\). Each remaining active edge joins an incidence vertex to
a candidate \(x\), and has a link of weight \(1/9\) to an active hub
edge at \(x\). This proves the connectivity assertion.

Suppose a retained link of weight \(1/2\) had been accepted by Kruskal.
All the strictly cheaper links just exhibited belong to \(L(G)[W]\),
because \(X\subseteq W\). Its endpoints would already have been in the
same component before its acceptance. This is impossible. Deleting
tree leaves introduces no new links, so the assertion holds for \(F\).
\end{proof}

\begin{theorem}\label{thm:output}
On \(G(B)\) the one-call shortcut returns exactly
\[
  D=C\cup\{h_0,h_1\},\qquad |D|=2q+2.
\]
This holds for every choice of root, intermediate vertex set and tie
order that yields a checked solution by the stated tree procedure.
\end{theorem}
\begin{proof}
A pivot belongs to \(C\cup\{h_0,h_1\}\) by Lemma~\ref{lem:cheap}.
Each \(x\in C\) has seven incident edges to \(M\). At most one of
these is inactive. Choose any active one, \(xm\), and a retained link
with endpoint \(xm\). Its pivot must be \(x\) or \(m\), and the latter
is excluded. Thus every candidate occurs as a pivot. Adding the two
hubs gives the claimed set, which is a CDS by the construction of
Theorem~\ref{thm:opt} with \(Y=U\).
\end{proof}

\section{The sharp bound}\label{sec:ratio}
\begin{theorem}\label{thm:ratio}
For every CDS \(S\) of \(G(B)\) the output satisfies
\(3|D|+2\le4|S|\). More precisely,
\[
 \frac{|D|}{\gamma_c(G(B))}
 =\frac{2q+2}{q+2+\tau(B)}
 \le\frac{4q+4}{3q+4}
 =\frac43-\frac{4}{3(3q+4)}.
\]
Equality in the upper bound holds if and only if \(B\) is bipartite.
The worst-case supremum for this output rule is \(4/3\).
\end{theorem}
\begin{proof}
The two formulas for the sizes give the exact fraction. Substitution
of \(\tau(B)\ge q/2\) gives the upper bound. Equivalently,
\(4|S|\ge 6q+8=3|D|+2\).

Equality for the optimum means \(\tau(B)=q/2\). In a cubic graph a
cover of this size has degree sum \(3q/2=|E_B|\), so it meets each
edge exactly once. It and its complement are independent. Conversely,
if \(B\) is bipartite, its colour classes have equal sizes by summing
degrees on the two sides. Each is a cover of size \(q/2\).

For each \(q=2r\) with \(r\ge3\), take two copies of
\(\mathbb Z/r\mathbb Z\) and join left \(i\) to right \(i,i+1,i+2\)
modulo \(r\). These bases are simple cubic bipartite graphs, so the
finite bound is attained for every even \(q\ge6\). At \(q=4\) the
sole base is \(K_4\) and the ratio is \(10/9\). The finite bounds tend
to \(4/3\) from below.
\end{proof}

The extremal bases are bipartite, whereas hardness allows arbitrary
cubic bases. In fact the same construction can encode hard instances
arbitrarily close to the supremum. Given a cubic graph \(B_0\) of
order \(p\), let \(B\) be its disjoint union with \(p^2\) copies of
\(K_{3,3}\). The two hubs still make \(G(B)\) connected. Now
\[
 q=p+6p^2,\qquad \tau(B)=\tau(B_0)+3p^2,\qquad
 \gamma_c(G(B))=q+2+3p^2+\tau(B_0).
\]
Thus the exact optimum recovers \(\tau(B_0)\) in polynomial time.
Since \(0\le \tau(B_0)-p/2\le p/2\), the output ratio tends to
\(4/3\) uniformly in the choice of \(B_0\). This padding argument
concerns exact hardness. The L-reduction of Corollary~\ref{cor:hard}
uses the unpadded construction.

The sharpness statement concerns Yoselin's specified output rule.
It gives no lower bound on what other algorithms can achieve. The
proof applies whenever the final tree has the stated cut property.
For instance, taking \(W=V(L(G))\) always permits such a tree.
For the numerical implementation the statement is conditional on a
successful return, since a failed solver certificate raises an exception.

\section{Checks on the fixed construction}\label{sec:checks}
We ran \lean{find_dominating_set} with its default solver and
\(\varepsilon=0.1\) on six graphs. In each run we checked the entire
returned set against \(C\cup\{h_0,h_1\}\), the single call, connectivity,
domination, bipartiteness and diameter. A separate flow-based integer
program solved by HiGHS computed the CDS optimum on \(G(B)\).
An independent check found a maximum clique in the complement of the
small base and used Theorem~\ref{thm:opt}. All three checks agreed
with the corresponding formulas. The two bases of order six illustrate
why the optimum can change while the output size stays fixed.

\begin{table}[ht]
\centering
\caption{Default Yoselin and exact CDS sizes. The last column compares
the two sizes on the same graph.}\label{tab:experiments}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Base \(B\) & \(q\) & \(|V(G)|\) & \(|D|\) & \(\gamma_c(G)\) & \(|D|/\gamma_c(G)\)\\
\midrule
\(K_4\)           & 4 & 40 & 10 & 9 & \(10/9\)\\
Triangular prism & 6 & 58 & 14 & 12 & \(7/6\)\\
\(K_{3,3}\)      & 6 & 58 & 14 & 11 & \(14/11\)\\
Cube             & 8 & 76 & 18 & 14 & \(9/7\)\\
Petersen graph   & 10 & 94 & 22 & 18 & \(11/9\)\\
Hexagonal prism  & 12 & 112 & 26 & 20 & \(13/10\)\\
\bottomrule
\end{tabular}
\end{table}

The experiment is reproducible with \lean{python -m tests.test_incidence}
from the project root. It uses Python 3.12, NetworkX 3.7 and SciPy 1.17.
The exact computations serve only to check these small instances.

\subsection*{What Lean verifies}
The Lean~4 development uses Mathlib~\cite{deMoura2021,Mathlib2020}.
The input type \lean{CubicBase} records a base graph, a vertex and
a numbering of each neighbourhood by three indices. The numbering
proves cubicity. Conversely, every finite nonempty cubic graph admits
such numberings. The construction ignores their order and the chosen
vertex. The functions \lean{doubled} and \lean{graph} implement
Definition~\ref{def:construction}. Every public statement refers
directly to the constructed graph. The theorem \lean{graph_facts}
derives connectivity, bipartiteness and triangle freeness. Theorems
\lean{family_threshold} and \lean{family_optimum}
verify the decision equivalence and the optimum formula.

The output theorem \lean{family_result} assumes the checked connected
edge domination conditions, the shortcut definition and \lean{KruskalCut}.
This last predicate requires each retained link to minimize weight across
some cut of the active vertices separating its ends. The component at
one end immediately before acceptance, restricted to \(X\), supplies
the cut. A strictly cheaper crossing link would have merged the sides.
Lean derives the exclusion of incidence pivots, the exact feasible output
and the inequality against every CDS. Theorem \lean{family_tight}
gives equality for a bipartite base. The complexity arguments, limit
and justification of the cut condition from the implementation are
on paper. The Lean proofs do not certify the numerical solver or Python execution.

\section*{AI provenance and acknowledgments}
The author used Claude Sonnet 5.5 from Anthropic to assist with the Python,
Lean and \LaTeX{} sources. OpenAI ChatGPT assisted with solver integration,
the construction and analysis, Lean proofs, testing and manuscript revision.
The author thanks Royce Ortiz.

\bibliographystyle{abbrvnat}
\bibliography{biblio}
\end{document}